\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,booktabs,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Clique Densities and Eigenfunction Supports in Paley Graphs},
 pdfsubject={Extremal combinatorics over finite fields},pdflang={en},
 pdfkeywords={generalized Paley graph, maximal clique, eigenfunction, joint support, finite field},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\DeclareMathOperator{\supp}{supp}
\theoremstyle{definition}

\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\begin{document}
\pdfbookmark[0]{Clique Densities and Eigenfunction Supports in Paley Graphs}{title}
\begin{center}
\vspace*{8pt}
{\fontsize{18}{22}\selectfont Clique Densities and Eigenfunction Supports\\[3pt] in Paley Graphs\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{2pt}
\begin{abstract}
Martin and Yip asked which limits of \(|S|/q\) occur for maximal
cliques \(S\) in \(\mathrm{GP}(q^2,d)\) with \(d\mid q+1\). For fixed \(d\ge2\)
we obtain exactly \(\{0\}\cup\{d^{-t}:t=0,1,\ldots\}\). The two-sided
approximation is uniform in \(d\) when \((q+1)/d\ge3\). For fixed \(d\)
a change of coordinates puts all but boundedly many points of a dense
clique on a subfield line. We count the conditions imposed by the
remaining points. The same method controls cancellation in each
nonprincipal eigenspace of the Paley graph on \(p^2\) vertices.
The second distinct support size is \(2p-2\) for every prime \(p\ge5\).
For fixed \(r\) and sufficiently large primes \(p\), the minimum joint
support of \(r\) independent eigenfunctions in that eigenspace is
\(r(p+2-r)\). We prove a sharper two-parameter formula and formalize
the results in Lean~4.
\end{abstract}
\tableofcontents

\section{Two questions about size}\label{sec:intro}

Suppose the differences of any two distinct points of a set in
\(\F_{q^2}\) are cubes, and \(3\mid q+1\). A line over \(\F_q\)
can supply \(q\) points. One point off that line keeps about a third
of them as neighbors. Two suitably chosen points keep about a ninth.
Could a set to which no point can be added have size asymptotic
to \(q/6\)? We show that it cannot. The main difficulty is to
recover a line from the size of the set alone.

\subsection{The reciprocal powers}

Write \(q=p^e\) for a prime power, \(F=\F_q\), \(E=\F_{q^2}\), and put
\[
 d\ge2,\qquad d\mid q+1,\qquad m=(q+1)/d,\qquad H=(E^\times)^d .
\]
Two distinct elements of \(E\) are adjacent in \(\mathrm{GP}(q^2,d)\) if their
difference belongs to \(H\). Since \(F^\times\subset H\), this gives
an undirected graph, also in characteristic two. We use \emph{maximal}
for maximal under inclusion. Every clique \(S\) has at most \(q\)
points, since \((x,y)\mapsto x+\alpha y\) is injective on \(S^2\)
for \(\alpha\in E^\times\setminus H\). Thus \(F\) is a maximum clique.
Write
\[
 \mathcal S_{q,d}=\{ |S|/q:S\text{ is a maximal clique in }\mathrm{GP}(q^2,d)\},
 \qquad L_d=\{0\}\cup\{d^{-t}:t=0,1,\ldots\}.
\]
For fixed \(d\), Martin and Yip\first{1} outlined constructions giving
each positive level in \(L_d\) (Remark~6.2). In the last paragraph of
their Section~6, p.~123, they conjectured that these levels and zero
exhaust the possible limits. We prove the first of the two converses to their
remark. Their numbered Conjecture~6.4 concerns \(\mathrm{GP}(q^d,d)\), where
the extension degree varies with the index. Neither that problem for
\(d>2\) nor the other converse concerning Peisert graphs is settled here.

\begin{theorem}[Uniform approximation]\label{thm:uniform}
For every positive integer \(K\) there is a \(Q(K)\) such that, whenever
\(q\ge Q(K)\) and \(m\ge3\), the inequality
\[
                    \big|\,|S|/q-d^{-t}\,\big|\le 1/K
\]
holds for some integer \(t\ge0\) for each maximal clique \(S\), and
for some maximal clique \(S\) for each integer \(t\ge0\).
The same \(Q(K)\) works for all admissible indices and characteristics.
\end{theorem}

\begin{cor}[Martin--Yip converse]\label{cor:my}
For fixed \(d\ge2\), the set of limits of \(x_q\in\mathcal S_{q,d}\)
along sequences of
odd prime powers \(q\to\infty\) with \(d\mid q+1\) is \(L_d\).
\end{cor}
\begin{proof}
There are arbitrarily large primes in the class \(-1\bmod d\) by
Dirichlet's theorem. For fixed \(d\) the restriction \(m\ge3\)
eventually holds. The first assertion of Theorem~\ref{thm:uniform}
puts every limit in the closed set \(L_d\). In the second assertion let
\(K\) tend to infinity, choosing successively larger admissible orders.
A fixed \(t\) gives \(d^{-t}\), and \(t=K\) gives zero.
\end{proof}

For \(d=2\) and odd \(q\ge5\), put \(\delta_q=q\bmod 4\).
Our earlier work excludes maximal clique sizes strictly between
\((q+\delta_q)/2\) and \(q\).\first{2}
Our subsequent paper\first{3} proves the dyadic limit set and a
structural result for dense cliques. The proof below includes that
case. For higher indices a different difficulty
arises even for a fixed \(d\). The binomial coefficients needed in
interpolation can be very sparse, and the characteristic can be two.
We use a multiple of the direction count \(m\) to find a low-degree
curve, then return to \(m\) to restrict its components. For growing
index we need a different estimate that permits exceptional subfields.

\subsection{How little space can several eigenfunctions occupy?}

In the ordinary Paley graph (\(d=2\), \(q\) odd), fix a sign
\(\epsilon\in\{1,-1\}\) and the adjacency eigenvalue
\((\epsilon q-1)/2\). All eigenfunctions below have complex values.
Goryainov, Masley and Shalaginov\first{4} asked in Problem~2 for the
eigenfunctions of minimum support. The known minimum is \(q+1\).
Its geometry leads to two further questions. How far away is the
next size? How much can the supports overlap if the eigenfunctions
must be independent?

\begin{theorem}[Support gap]\label{thm:gap}
For each of the two signs and every prime \(p\ge5\), the two least
distinct support sizes in the graph on \(p^2\) vertices are
\(p+1\) and \(2p-2\).
\end{theorem}

To state the joint result, take \(q=p\) an odd prime, set
\(P=E\cup\{\infty\}\), and let \(\chi\) be the quadratic character
of \(E\), with \(\chi(0)=0\). The symmetric conference matrix \(C\)
has entries \(\chi(x-y)\) for finite \(x,y\), ones between infinity
and every finite point, and zero at \((\infty,\infty)\).
Call an eigenvector for \(\epsilon p\) with exactly \(p+1\)
nonzero entries, each \(1\) or \(-1\), a \emph{mode}.
For a space \(V\) of functions put
\(\supp V=\bigcup_{f\in V}\supp f\).

\begin{theorem}[Joint support]\label{thm:joint}
Fix \(k\ge1\). For all sufficiently large primes \(p\) depending
only on \(k\), for either sign and \(1\le r\le k\), consider the
\(r\)-dimensional subspaces \(V\) of the \(\epsilon p\)-eigenspace
of \(C\) that are contained in no span of fewer than \(k\) modes.
Then
\begin{equation}\label{eq:joint}
       \min_V|\supp V|=k(p+2-k)-(k-r)(k-r+1).
\end{equation}
An extremal space can be chosen to vanish at infinity.
\end{theorem}

\begin{cor}\label{cor:affine}
For each fixed \(r\ge1\) and all sufficiently large primes \(p\),
the minimum joint support of \(r\) independent eigenfunctions
for either one of the two nonprincipal adjacency eigenvalues on
\(E\) is \(r(p+2-r)\).
\end{cor}

The proof of the corollary is given with the theorem. The two
parameters distinguish the dimension of a space from the number
of elementary functions needed to contain it. At \(k=3\) the three
minima in increasing order of \(r\) are \(3p-9,3p-5,3p-3\). At
\(k=2,r=1\) the value is \(2p-2\). Theorem~\ref{thm:gap} gives the
full prime range for the latter phenomenon. The diagonal \(k=r\) is
the complex analogue of a generalized Hamming weight.\first{5}

De Bruyn, Goryainov, Xie, Yan and Zullo\first{6} constructed bases of
both affine eigenspaces consisting of minimum-support eigenfunctions.
Here the issue is how few modes can span a space with small support,
and how much cancellation that many modes allow.

There is a useful comparison with codes on surfaces. For \(r=1\),
\eqref{eq:joint} reads \(k(p+3-2k)\). The same polynomial occurs in
Couvreur's bound\first{7} (Proposition 4.1(iii)) for the weight of a
dual codeword. On a smooth quadric with hyperplane class \(H_0\),
one has \(H_0^2=2\) and canonical class \(-2H_0\). With evaluation
divisor \((p-1)H_0/2\) and a minimal reduced supporting curve of
class \(kH_0\), his intersection bound, under its vanishing hypothesis,
is \(2k((p-1)/2+2-k)\). There \(k\) measures a divisor class.
Here it measures a span over \(\mathbb C\). Recovering this span
from a modular relation is a central step in Section~\ref{j:section}.

The link between the two questions is a counting problem over a
subfield. For cliques we must count points passing several power
tests. For joint supports we must separate portions of circles
where different signed functions could cancel. We give one
multiplicity argument for both tasks in Section~\ref{sec:count}.

\section{Large cliques and exceptional subfields}\label{sec:stable}

A clique determines at most \(m\) directions in the affine plane
over \(F\), since \(H/F^\times\) has size \(m\). For \(q\) prime
the direction bound of Sz\H onyi\first{8} and independently
Blokhuis (see Theorem 4 of Fancsali, Sziklai and Tak\'ats\first{9})
already bounds a noncollinear set of this kind by \(2m-3\).
At size \(q\), Blokhuis\first{10} for squares and
Sziklai\first{11} for general powers showed that only lines occur.
For odd prime powers and \(m\ge3\), Goryainov, Shalaginov and Yip\first{12}
give the bound \((m-1)^2\) for a nonmaximum maximal clique,
with an improvement in certain cases (Theorem~6.1). Their
Example~5.9 illustrates the obstruction to a general linear bound.
We determine exactly when a second subfield can occur among
normalized maximal cliques of size at least \(2m-2\).

Call a set normalized if it contains \(0,1\). For distinct \(u,v\) in a clique \(S\), the map
\(z\mapsto(z-u)/(v-u)\) normalizes \(S\) and preserves adjacency.

\begin{theorem}[Subfield alternative]\label{thm:stable}
Suppose \(m\ge3\). The normalized maximal cliques of size at least
\(2m-2\) are \(F\) and the subfields \(\F_{b^2}\) with
\begin{equation}\label{eq:exception}
 b=p^j,\quad j\ge1,\quad q=b^{2h+1},\quad h\ge1,\quad
 b+1\mid m,\quad 2m-2\le b^2 .
\end{equation}
For given \(q,d\) at most one \(b\) satisfies these conditions.
\end{theorem}

For instance \(q=b^3\), \(d=b^2-b+1\) gives \(m=b+1\),
as in Example 5.9 of Goryainov, Shalaginov and Yip\refn{12} for odd \(b\).
Here the exceptional clique has \(b^2\) points. The alternative
is useful precisely because \(b^2\le q^{2/3}\), even when a bound
linear in \(m\) fails.

\subsection{A grid of pure powers}

\begin{lemma}\label{lem:pure}
Let two injective lists \(x_i,y_i\) in a field of characteristic
\(p>0\) take the values \(0,1\) at the same two indices.
Suppose \(N\) is their common length, \(a,b<N\) are positive,
and
\[
            (x_i-x_j)^a=(y_i-y_j)^b\quad\text{for all }i,j.
\]
If \(N\ge a+b-1\), or if \(a=b\) and \(N\ge2a-2\), then either
\(y_i=x_i^{p^u}\) for all \(i\), with \(p^u\le a\), or the
reverse relation holds with \(p^u\le b\).
\end{lemma}

\begin{proof}
First assume \(a,b\ge2\) and \(p\nmid ab\). Interpolate a polynomial
\(G\) of bidegree at most \((a,b)\) by imposing
\[
 G(x_i,Y)=(y_i-Y)^b,\qquad G(X,y_j)=(X-x_j)^a .
\]
Indeed, the first prescriptions at \(a+1\) nodes imply all the
second ones by evaluation on the grid, and these recover every
first prescription. Both leading coefficients are constants,
respectively \(1\) in \(X\) and \((-1)^b\) in \(Y\).

We claim that \(G\mid G_XG_Y\). To interpolate the quotient prescribe
\[
 Z(x_i,Y)=b\,\frac{G_X(x_i,Y)}{Y-y_i},\qquad
 Z(X,y_j)=a\,\frac{G_Y(X,y_j)}{X-x_j}.
\]
The numerators vanish at the indicated roots. Constancy of the leading
coefficients gives degrees at most \(b-2,a-2\), respectively.
Off the diagonal both values are \(G_XG_Y/G\). On the diagonal
they are \(bG_{XY}\) and \(aG_{XY}\), so they agree for \(a=b\).
If \(a\ne b\), fix \(i\) and interpolate the first prescriptions
at \(a-1\) other vertical lines to predict the value at \(x_i\).
At every \(y_j\) outside those indices the prediction agrees with
the horizontal prescription by its degree in \(X\). Except possibly
at \(j=i\), it thus agrees with the vertical one as well. This gives
\(N-a\ge b-1\) agreements in degree \(b-2\), enough to force agreement
at \(i\). Interpolation now gives a single \(Z\).

The difference \(G_XG_Y-GZ\) vanishes on all the marked lines
and has bidegree at most \((2a-2,2b-2)\). At least one bound is
below \(N\), except possibly at \(N=2a-2=2b-2\).
There the coefficient of \(Y^{2b-2}\) has \(X\)-degree at most
\(a-1\), since the leading \(Y\)-coefficients of \(G\) and \(G_Y\)
are constant. It vanishes at every \(x_i\), hence identically,
proving the claim. Both derivatives are nonzero and neither is
divisible by \(G\), so \(G\) splits into two nonconstant factors.

Each factor has constant nonzero leading coefficients in both
variables, hence positive degrees in both. A factor of bidegree
\((a',b')\) restricts on every marked line to the corresponding
pure power of exponent \(a'\) or \(b'\), times a constant independent
of the line. The grid point with \(x_i=1,y_j=0\) equates the
two multipliers when the powers are written as above. We have
therefore reduced both exponents.

To finish, among all identities for the original lists with powers
\(p^s u\le a\) and \(p^t v\le b\), minimize \(u+v\).
Absorbing factors of \(p\) makes \(u,v\) prime to \(p\).
Use the lists \(x_i^{p^s},y_i^{p^t}\) with exponents \(u,v\).
The size hypothesis persists, since any strict decrease at the
equal-exponent boundary gives \(u+v\le N+1\). The splitting
argument excludes \(u,v\ge2\). If \(u=1<v\), comparison with
the nodes \(0,1\) makes \(Y^v-(Y-1)^v\) equal to \(1\) at \(N>v\)
distinct values. This is impossible by differentiation at \(0\).
The reversed case is identical. Cancelling common Frobenius powers
when \(u=v=1\) proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
In a clique, differences \(z\) satisfy \(z^m=(z^q)^m\).
Apply Lemma~\ref{lem:pure} to the coordinates \(x,x^q\) with both
exponents \(m\). Since conjugation is an involution, either outcome
gives \(x^q=x^b\) on the clique for some \(b=p^j\le m\).
If \(j=0\), maximality gives \(F\). Otherwise \(0<j<e\), and each
point has prime Frobenius periods \(2j\) and \(e-j\). Their gcd
must exceed \(j\), because there are more than \(m\ge p^j\)
points. Thus the gcd is \(2j\), giving \(q=b^{2h+1}\) with \(h\ge1\).

For each nonzero difference \(z\), the ratio \(z^q/z=z^{b-1}\)
has order dividing both \(m\) and \(b+1\). If \(g=\gcd(m,b+1)<b+1\),
then \(2g\le b+1\) and \(g<b\). Applying the lemma with exponents
\(g,g\) gives \(x^q=x^{p^i}\) with \(p^i<b\), impossible on more
than \(b\) roots of \(X^b-X^{p^i}\). Thus \(b+1\mid m\), and
all of \(\F_{b^2}\) is a clique by the same difference test.
Maximality gives equality.

If \(b<c\) were two candidates, write \(m=(b+1)u=(c+1)v\).
Then \(0<v<u<b\) by \eqref{eq:exception}, yet \(u\equiv v\bmod b\)
because \(b\mid c\). Finally every listed exceptional field is
maximal. Any maximal extension contains \(0,1\) and is on the list.
It cannot be \(F\), since \(2j\nmid e\). Uniqueness leaves only
the field itself. The size of \(F\) already proves its maximality.
\end{proof}

\section{Counting simultaneous power conditions}\label{sec:count}

On a line the tests for adjacency to several exterior points become
power conditions in one variable. Martin and Yip\refn{1}
(Theorem~1.3) give the common-neighbor estimate in every
characteristic, with error at most \((2s-1)\sqrt q\) for \(s\ge1\)
tests. We give a multiplicity proof that also supplies the sign patterns
used in Section~\ref{j:section}. It is a version of Stepanov's
method.\first{13} A determinant allows us to impose all the conditions
at once, including when \(d\) is composite.

\begin{lemma}\label{lem:tests}
Let \(f_1,\ldots,f_s\) be nonzero polynomials over an algebraic
closure of \(F\). Each \(f_i\) must have a simple root at which
no other \(f_j\) vanishes. For arbitrary polynomials \(A_i\), the
number of \(x\in F\) with
\[
            f_i(x)\ne0,\qquad f_i(x)^m=A_i(x)\quad(1\le i\le s)
\]
is at most \(q/d^s+O(\sqrt q)\). The constant depends only on
\(d,s\) and upper bounds for the degrees.
\end{lemma}

\begin{proof}
Write \(L=\overline F\), \(g=\prod_i f_i\), \(n=\deg g\),
\(D=d^s\), and \(Z_b=\prod_i f_i^{mb_i}\) for \(0\le b_i<d\).
We first show that
\begin{equation}\label{eq:testgrid}
 X^{i+qj}Z_b(X),\qquad 0\le i<u,\quad 0\le j<v
\end{equation}
are linearly independent if \(D(u-1+n)<q\). Over \(L[X,Y]\)
adjoin \(z_i\) subject to
\[
              z_i^d=f_i(X) f_i^{(q)}(Y),
\]
where \((q)\) acts on the coefficients. Monic division gives a
free module with basis \(z^b\). Over \(L(X,Y)\) it is a field.
Indeed, choose roots in a splitting field. Since \(p\nmid d\) and
all \(d\)-th roots of unity are present, the Galois group acts on
these monomials by characters. Equal characters would put the
quotient of two monomials in \(L(X,Y)\). Taking its \(d\)-th
power and comparing valuations at the distinguished root of each
\(f_i(X)\) gives \(d\mid b_i-b'_i\) for all \(i\). Thus the
characters are distinct. The monomials are independent, as one sees
by applying an automorphism to a shortest relation and eliminating
one term. This proves the field assertion.

For a nonzero coefficient array in \eqref{eq:testgrid}, form
\(\sum_b U_b(X,Y)z^b\) with the same coefficients on \(X^iY^jz^b\).
Its multiplication determinant is nonzero, of \(X\)-degree at most
\(D(u-1+n)\), since each exponent wraps past \(d-1\) at most once
in each product. Substitution \(Y=X^q\) preserves nonvanishing
because the \(X\)-degree is below \(q\). After substitution,
\(z_i=f_i(X)^m\) solves the equations. If the combination in
\eqref{eq:testgrid} vanished, evaluation on this solution would
give a nonzero left null vector of the multiplication matrix.

Choose a bound \(B\) on the degrees of \(\prod_i A_i^{b_i}\).
Put \(t=Dh,\ v=h+1,\ u=h(v+tn+B)+1\), taking \(h\) a small
positive constant times \(\sqrt q\), rounded down. For sufficiently
large \(q\) the degree restriction holds and \(t\le q\).
Write \(\partial^{[l]}\) for the coefficient of \(T^l\) after
\(X\) is replaced by \(X+T\). For \(l<t\) the expressions
\[
 H_{bil}=g^l\,\partial^{[l]}(X^iZ_b)/Z_b
\]
are polynomials of degree at most \(i+ln\). Indeed at most \(l\)
factors can receive a positive derivative order, and \(g^l\)
supplies the lost factors. Impose on the coefficients \(c_{bij}\)
the polynomial identities
\[
         \sum_{b,i,j}c_{bij}X^jH_{bil}\prod_\nu A_\nu^{b_\nu}=0
         \qquad(0\le l<t).
\]
There are at most \(t(u+v+tn+B)<Duv\) scalar equations.
A nonzero solution gives a nonzero polynomial in \eqref{eq:testgrid}.
At any counted point, \(X^{qj}\) has value \(x^j\) and its positive
derivatives below order \(q\) vanish. The identities give
multiplicity at least \(t\) there. For \(R\) such points this gives
\[
             DhR\le u-1+qh+m(d-1)n,
\]
which proves the estimate.
\end{proof}

\begin{lemma}\label{lem:patterns}
For fixed \(d,s\) and \(v_1,\ldots,v_s\in E\setminus F\) in distinct
conjugate pairs, the number of \(x\in F\) with \(x-v_i\in H\) for
all \(i\) is \(q/d^s+O_{d,s}(\sqrt q)\).
For \(q=p\) odd prime, take \(s\) polynomials of degree at most two
over \(\F_p\) with the simple-root property of Lemma~\ref{lem:tests}.
Any prescribed list of quadratic signs on their nonzero values is
attained \(p/2^s+O_s(\sqrt p)\) times.
\end{lemma}
\begin{proof}
Use
\[
 f_i=(X-v_i^q)(X-v_i)^{d-1},\qquad
 A_i=\zeta_i(X-v_i^q)(X-v_i),\qquad \zeta_i^d=1.
\]
The root \(v_i^q\) is exclusive to \(f_i\). At a base-field point,
\[
 \frac{f_i(x)^m}{(x-v_i^q)(x-v_i)}
   =\left(\frac{x-v_i^q}{x-v_i}\right)^m
   =(x-v_i)^{(q^2-1)/d}.
\]
The \(d^s\) possible tuples partition \(F\). Subtracting the upper
bounds for all other tuples gives the lower bound for any one of them.
Take every \(\zeta_i=1\). For the second assertion use \(d=2\) and
\(A_i=\pm f_i\) on the specified polynomials. Discarding at most
\(2s\) roots leaves a partition into \(2^s\) sign classes. Apply the
same subtraction.
\end{proof}

\section{Finding a line in a dense clique}\label{sec:incidence}

Put \(m=(q+1)/d\). Each pair \(z,w\) in a clique satisfies
\begin{equation}\label{eq:ipair}
 (z-w)^m=(z^q-w^q)^m,
\end{equation}
since \(m(q-1)=(q^2-1)/d\). We use this identity twice. A
well-chosen power of it places the points \((z,z^q)\) on a curve
of low degree. The original identity forces any component with
enough of these points to be the graph of a fractional linear map.

\begin{prop}\label{prop:rich}
Fix \(d\ge2\), \(0<\eta\le1\) and \(B>0\). For all sufficiently
large \(q=p^e\) with \(d\mid q+1\), every clique \(S\) of size
at least \(\eta q\) in \(\mathrm{GP}(q^2,d)\) admits a fractional
linear map \(T\) over \(E\) with nonzero determinant such that
\[
 \bigl|\{z\in S:T(z)=z^q\}\bigr|>B\sqrt q .
\]
\end{prop}

The interpolation at pairs and extraction at a pole follow the
dyadic case,\refn{3} building on Cochrane's interpolation
argument\first{14} and the clique gap proof.\refn{2} Two issues arise
here. The binomial coefficients of \(m\) can be sparse, particularly
in characteristic two. Also, the determinant used for squares needs
a multiplier that distinguishes its two coordinates.

\subsection{A relation on ordered pairs}

Work over \(\Omega=\overline E\), write \(y_z=z^q\), and call
\((z,y_z)\) a mark. Set
\[
 b=\lfloor d/2\rfloor,\qquad x=b/d,\qquad
 g=bm=\lfloor xq\rfloor+1,\qquad D=g+h-1,
\]
where \(h=4\lceil2/\eta\rceil\).
We have \(1/3\le x\le 1/2\), \(D<q\) and \(2D<h|S|\) for large
\(q\). Let \(\partial^{[i]}P(X)=[U^i]P(X+U)\) and put
\[
   G=(T-Y)(T-Z),\quad G^g=\sum_r C_r(Y,Z)T^r,\quad
   P_{zw}=(X-z)(X-w).
\]
Let \(I(n)\) be the set of nonnegative integers digitwise bounded
by \(n\) in base \(p\). For \(1\le s\le q\), put
\(I_i=I(\lfloor g/p^i\rfloor)\) and define
\[
 \Lambda=s^2+4s\sum_{i=0}^e\min\{s,p^i\}\,|I_i+I_i|.
\]

\begin{lemma}\label{lem:irank}
The coefficients in \(X\) of all
\(y_z^u y_w^v P_{zw}^{D}\), \(0\le u,v<s\), viewed as functions
of \((z,w)\in S^2\), span a space of dimension at most
\(h^2\Lambda\).
\end{lemma}

\begin{proof}
For \(r>0\) and \(\ell=p^{\nu_p(r)}\), compare the coefficients
of \(T^{r-\ell}\) in
\[
 G^\ell\partial^{[\ell]}G^g
 =G^g\sum_{i=0}^{\ell}\binom gi\binom g{\ell-i}
        (T-Y)^{\ell-i}(T-Z)^i .
\]
On the left \(C_r\) occurs with multiplier
\((YZ)^\ell\binom r\ell\). All other terms on either side use
earlier coefficients with multipliers of separate degrees at most
\(\ell\). The binomial factor is nonzero by the base-\(p\) expansion
\((1+T)^r=\prod_i(1+T^{p^i})^{r_i}\), where \(r_i\) are the digits
of \(r\). Thus, in spanning \(Y^u Z^v C_r\), we may reduce every
term with \(u,v\ge\ell\) to earlier indices by multiplying the
recurrence by \(Y^{u-\ell}Z^{v-\ell}\). The remaining terms cost
at most \(2s\min\{s,\ell\}\) dimensions per \(r\).
Expanding the factors of \(G^g\) shows that \(C_r\ne0\) requires
\(r\in I(g)+I(g)\). For \(\ell=p^i\) this puts \(r/\ell\)
in \(I_i+I_i+\{0,1\}\), the final bit allowing for a carry.
Since \(2g\le q+1<p^{e+1}\), summing gives \(\Lambda\)
including the initial coefficient.

Hasse derivatives of orders below \(h\) at all \(t\in S\) determine
any polynomial of degree at most \(2D\), by the root count with
multiplicity. Each such derivative of \(P_{zw}^D\) at \(t\) is
\(P_{zw}(t)^g\) times a polynomial of separate degrees below \(h\)
in \(z,w\). By \eqref{eq:ipair} this first factor equals
\(G(y_t)^g\) evaluated at \(Y=y_z,\ Z=y_w\).
Multiplication by the \(h^2\) possible monomials in \(z,w\) gives
the asserted bound.
\end{proof}

\subsection{Counting usable derivatives}

Let \(\mathcal R=\{0\le r<D:\binom Dr\ne0\text{ in }\Omega\}\),
\(R=|\mathcal R|\), and \(N=hs\). We choose \(s\) and a width
\(J\), both \(o(\sqrt q)\), with
\begin{equation}\label{eq:igain}
              R s^2>3h^2\Lambda .
\end{equation}
We will use one of the following two conditions.
\begin{align}
 J&=L+N,\quad L\text{ a power of }p,\quad
                 D\bmod L\le L-N, \label{eq:ilong}\\
 J&=2N,\quad N\le D\bmod p\le p-N . \label{eq:ishort}
\end{align}
The base-\(p\) digits of \(\lfloor xq\rfloor\) are the first \(e\)
digits after the radix point of \(x\). Every fractional part
\(\{p^i x\}\) belongs to \([1/d,1-1/d]\) since \(p\nmid d\).
In particular, for \(L=p^i\le q\) the low block is
\(\lfloor L\{p^{e-i}x\}\rfloor\). Thus the least power \(L\) of
\(p\) at least \(d(N+h)\) gives \eqref{eq:ilong} whenever
\(L\le q\). Also \(\Lambda\ll s(e+2)q\), since
\(|I_i+I_i|\le2g/p^i+1\).

\Hd{Large primes.}
Suppose \(p\) exceeds a fixed cutoff depending on \(d,h\), at
least \(d^{12}\) and \(2d(h+1)\). Each digit of
\(\lfloor xq\rfloor\) plus one is at least \(p/d\), and adding
\(h\) produces no carry. The same base-\(p\) expansion used above
shows that \(R+1\) is the product of the digits of \(D\) each
increased by one. Hence \(R\ge q/(2d^e)\).
Take \(s=\lceil C_h(e+2)d^e\rceil\) with \(C_h\) large enough
for \eqref{eq:igain}. For \(e\ge3\), we use \eqref{eq:ilong}
since \(L+N\ll_{d,h}ps\ll_h(e+2)q^{1/3+1/12}=o(\sqrt q)\).
For \(e\le2\), \(N\) is bounded and \(p\) tends to infinity,
so the low digit gives \eqref{eq:ishort}.

\Hd{Bounded primes.}
Fix an admissible prime \(p\) below the cutoff. Choose \(a>0\)
with \(p^a\equiv-1\pmod d\). The digits of \(x\) repeat in
blocks of length \(2a\), with digits \(a\) places apart summing
to \(p-1\). Indeed \(\{p^{i+a}x\}=1-\{p^i x\}\).
Adding \(h\) changes only a bounded final block by the low-block
bound. Take \(s=\lfloor\sqrt q/(e+1)\rfloor\), so
\eqref{eq:ilong} gives \(J=o(\sqrt q)\).
In a complete period each pair of complementary digits contributes
\((i+1)(p-i)\ge p\) to the product. For odd \(p\) the first
digit \(\lfloor px\rfloor\) lies strictly between \(0\) and
\(p-1\), giving a strict gain. Thus \(R\gg q^{1/2+\delta}\)
for some \(\delta>0\), and \eqref{eq:igain} follows.

For \(p=2\) we only have \(R\gg\sqrt q\). We gain instead in
\(\Lambda\). Each one-bit of \(\lfloor g/2^i\rfloor\) gives
at most three possible contributions to a sum from \(I_i+I_i\).
There are \((e-i)/2+O_d(1)\) such bits by complementarity and the
bounded effect of adding one. Thus \(|I_i+I_i|\ll_d(q/2^i)^{4/5}\)
since \(3^5<2^8\). Splitting the geometric sums
at \(2^i=s\) gives
\[
 \Lambda\ll_d s^2+q^{4/5}s^{6/5}=o(Rs^2).
\]
This proves \eqref{eq:igain} uniformly, as only finitely many
bounded primes occur.

\subsection{Extracting an equation at a pole}

\begin{lemma}\label{lem:icurve}
Some nonzero polynomial over \(\Omega\) of bidegree at most
\((J,s-1)\) vanishes on all the marks.
\end{lemma}

\begin{proof}
There are polynomials \(A_{rv}(X,Y)\) of degrees below \(q,s\)
respectively, not all zero, satisfying
\begin{equation}\label{eq:irel}
 \sum_{r\in\mathcal R,\ 0\le v<s}
 A_{rv}(X,y_z)y_w^v\partial^{[r]}P_{zw}^{D}=0
                  \qquad(z,w\in S).
\end{equation}
Indeed there are \(qRs^2\) unknowns. Each coefficient vector of
the sum belongs to the space of Lemma~\ref{lem:irank}, since
differentiation and shifts in \(X\) preserve that span. Thus
\((q+2D)h^2\Lambda<qRs^2\) scalar conditions suffice.

Suppose the lemma false. Set missing \(A_{rv}\) equal to zero
and take \(t\) maximal with some \(A_{tv}\ne0\).
Fix \(z\) and put \(U=X-z,\ W=X-w\) for \(w\ne z\).
The columns \(W^{-j}y_w^v\) indexed by \(0\le j<J,\ 0\le v<s\)
on \(w\in S\setminus\{z\}\) are independent modulo \(U^J\).
Indeed, a dependence at \(U=0\), multiplied by \((z-w)^J\),
would give a nonzero polynomial of the indicated bidegree
vanishing even at the omitted mark. A nonzero maximal minor at
\(U=0\) remains a unit modulo \(U^J\).
Multiply \eqref{eq:irel} by \(U^t/P_{zw}^D\) and expand the
derivative of \(U^DW^D\). With out-of-range binomial coefficients
zero, this gives
\[
 \sum_{j=0}^t\sum_{v<s}
 \binom Dj U^j W^{-j} y_w^v
 \sum_{r=0}^t\binom D{r-j}U^{t-r} A_{rv}(X,y_z)=0.
\]
Fix \(v\), write \(B_r=U^{t-r}A_{rv}(X,y_z)\), and discard
terms with \(j\ge J\) modulo \(U^J\). Independence and removal of
\(U^j\) give
\begin{equation}\label{eq:iband}
 \sum_{r=0}^t\binom D{r-j}B_r=0\pmod{U^N}
 \qquad(0\le j\le J-N,\ \tbinom Dj\ne0\text{ in }\Omega).
\end{equation}
Only \(t-N<r\le t\) can contribute.

In \eqref{eq:ilong} choose \(j=t\bmod L\). Both \(j\) and
\(t-j\) are digitwise bounded by \(D\), since \(t\in\mathcal R\).
For earlier contributing indices either \(r<j\) or
\((r-j)\bmod L=L-(t-r)>D\bmod L\). Only the term at \(t\)
survives.

In \eqref{eq:ishort} use rows \(0\le j\le l=\min(t,N-1)\).
Starting with lower index \(a=t-l\) and upper argument \(D'=D\),
eliminate the first index by
\[
 (r-a)\binom{D'+1}{r-j}
 =(j-a)\binom{D'}{r-j}
  +(D'+1+j-a)\binom{D'}{r-j-1}.
\]
This replaces \(B_r\) by \((r-a)B_r\), increases \(D'\) and
\(a\) by one and drops the last row. After \(l\) steps,
\(\binom{D+l}t l!B_t=0\bmod U^N\). The multiplier is a unit,
since \(l<p\) and adding \(l\) causes no carry.

In either case \(U^N\mid A_{tv}(X,y_z)\) for every \(z,v\).
Choose \(v\) with \(A_{tv}\ne0\). Its specialization
\(A_{tv}(X,X^q)\) is nonzero, since the blocks of \(q\)
coefficients do not overlap. But \(X^q-y_z=(X-z)^q\), so this
polynomial of degree below \(qs\) has at least \(N|S|>qs\)
zeros with multiplicities.
\end{proof}

\subsection{An asymmetric moving determinant}

We recall a useful intersection bound, including the case of
singular marks. Suppose coprime plane polynomials of bidegrees
\((a,b)\) and \((c,l)\) vanish at a finite set of points, the
second to order at least \(j\) at each point. Then \(j\) times
the number of points is at most \(al+bc\). Indeed, in the box of
polynomials of separate degrees at most \(n\), the sum of the
spaces of multiples of the two polynomials has codimension
\(al+bc\) for large \(n\). This follows by subtracting the two
shifted box dimensions from \((n+1)^2\) and adding the dimension
for their product, which gives the intersection. On the other
hand, at each point reduce modulo the first polynomial and the
\(j\)-th power of the point ideal. This quotient has dimension
at least \(\binom{j+1}2-\binom j2=j\), since the first polynomial
vanishes there. By the Chinese remainder theorem the box maps
onto the direct sum of these quotients for large \(n\), killing
both spaces of multiples.

Factor the equation from Lemma~\ref{lem:icurve} over \(\Omega\).
For each irreducible factor of bidegree \((a,b)\), raise the
coefficients to the \(q\)-th power and interchange variables.
All its marks lie on the transformed curve too, since
\(y_z^q=z\). Unless the two factors are associates, they share at
most \(a^2+b^2\) marks. These contributions sum to at most
\(J^2+(s-1)^2=o(q)\). The remaining components have bidegrees
\((f,f)\) with \(\sum f\le s-1\). One of them therefore has
\[
              M>\max\{B,64d\} f\sqrt q
\]
marks, since otherwise these components also account for only
\(o(q)\) marks.

\begin{lemma}\label{lem:irigid}
For such a component one has \(f=1\).
\end{lemma}

\begin{proof}
Write \(\Phi=0\) for the irreducible equation. On a copy of this
curve with coordinates \(u,v\), let \(V_i\) be the restrictions
of polynomials of separate degrees at most \(i\). For \(i\ge f\)
we have
\[
 L_i=\dim V_i=(i+1)^2-(i-f+1)^2=f(2i+2-f)
\]
by counting multiples of \(\Phi\).
Take \(j=\lfloor\sqrt q\rfloor,\ k=2j\), so \(f\le j\).
Evaluation at the \(M\) marks is injective on \(V_{d(k+1)}\)
by the intersection bound, since \(M>2fd(k+1)\). This remains
true after extending scalars.

Let \((X,Y)\) be a generic point on a second, moving copy of the
curve. Interchange coordinates on both copies if necessary to
ensure that \(\Phi_v\ne0\), where the subscript denotes partial
differentiation. This is possible since \(\Omega\) is perfect and
\(\Phi\) is irreducible. Both \(q\)-power identities and
\eqref{eq:ipair} are symmetric under that interchange. Put
\[
 A=X-u,\qquad D_1=Y-v,\qquad P=A^{q-m}D_1^{m-1}.
\]
At two distinct marks \(A^q=D_1\) and \(A^m=D_1^m\), so \(P=1\).

We claim that over the moving function field there exist
\(Z,U\in V_k\) after scalar extension, with \(Z\ne0\), such that
\begin{equation}\label{eq:imove}
             PZ=U\quad\text{at all indexing marks}.
\end{equation}
Consider the two blocks of columns evaluating \(P V_k\) and
\(V_k\) at these marks in fixed bases. Each full-column minor is a
polynomial in \(X,Y\) of separate degrees at most \(qL_k\).
At a moving mark \((x_0,y_0)\), set \(A_0=x_0-u,\ D_0=y_0-v\).
Choose the first basis to include a basis of
\((A_0D_0)^j V_{k-j}\). Multiplication by this factor is injective,
and the basis change scales the minor by a nonzero constant.

For each such column arising from \(V\in V_{k-j}\), expand
\(P(A_0D_0)^j V\) about the mark. In bidegree \((r,s')\)
with \(r+s'<j\), the coefficient, up to the binomial factors, is
\[
 A_0^{q-m+j-r}D_0^{m-1+j-s'}V
              =A_0^{j-r}D_0^{j-s'}V
\]
on the indexing marks. This holds at the matching mark too since
both remaining exponents are positive. Each right side lies in
\(V_k\). Subtracting these terms via the second block makes the
column vanish to order at least \(j\). The minor thus vanishes to
order at least \(jL_{k-j}\) at each moving mark. Since \(q\le4j^2\),
\(L_k\le6fj\) and \(L_{k-j}\ge fj\),
\[
         MjL_{k-j}>2fqL_k .
\]
The intersection bound forces every such minor to vanish on the
curve. This proves \eqref{eq:imove}, by injectivity of the second
block.

Raise \eqref{eq:imove} to the \(d\)-th power. At each indexing
mark we have \(u^q=v,\ v^q=u\). The equalities
\(d(q-m)+1=(d-1)q\) and \(d(m-1)+d-1=q\) give
\begin{equation}\label{eq:itransfer}
 (X-u)(Y-v)^{d-1} U^d=(X^q-v)^{d-1}(Y^q-u)Z^d .
\end{equation}
Both sides belong to \(V_{d(k+1)}\) over the moving field,
so this is an identity on the whole indexing curve.

Over an algebraic closure of the moving field,
\(\Phi(X,v)\) has \(f\) distinct roots, since \(X\) is
transcendental over \(\Omega\). Indeed, Gauss's lemma gives
irreducibility over \(\Omega(X)\), and \(\Phi_v\ne0\) gives separability.
At each such root \(v_0\), \(u-X\) is a local parameter
on the indexing curve by the nonzero derivative. Neither
\(Y^q-X\) nor \(X^q-v_0\) vanishes. Indeed
\(\Phi(Y^q,Y)\) and \(\Phi(X,X^q)\) are nonzero, since both
coordinates are transcendental and \(f<q\) makes the powers
of distinct monomials distinct in each substitution.
The indexing curve remains irreducible under scalar extension
as \(\Omega\) is algebraically closed. Hence \(Z\) and, by
\eqref{eq:itransfer}, \(U\) are nonzero functions on it.
If \(v_0\ne Y\), the orders in \eqref{eq:itransfer} are
\(1\bmod d\) on the left and \(0\bmod d\) on the right.
Consequently all the roots equal \(Y\), forcing \(f=1\).
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:rich}]
An irreducible equation of bidegree \((1,1)\) gives a fractional
linear map of nonzero determinant, since a singular coefficient
matrix would factor the equation. It is defined over \(E\) because
three distinct marked pairs already determine it over that field.
The chosen component contains more than \(B\sqrt q\) marks.
\end{proof}

\section{From one line to the full spectrum}\label{sec:conclude}

\subsection{Why only a bounded number of tests survive}

Fix \(d\ge2\) and \(\eta>0\). For any clique \(S\) with
\(|S|\ge\eta q\), take a set of more than \(B\sqrt q\) vertices on
the correspondence of Proposition~\ref{prop:rich}, with \(B\) to be
chosen in terms of \(d\). Pick one of them, \(b\), and replace \(S\) by
\[
                 \{0\}\cup\{(z-b)^{-1}:z\in S\setminus\{b\}\}.
\]
All the new differences belong to \(H\) for distinct points, by
subtraction of fractions and \(-1\in H\). This operation preserves
maximality, since a larger clique containing zero could be inverted
back. If \(T(z)=z^q\) and \(T(b)=b^q\), then
\((T(z)-T(b))^{-1}\) is affine in \((z-b)^{-1}\). Thus the transformed
points of the correspondence, apart from the pole, satisfy
\(w^q=\alpha w+\beta\). Translating one of these points to zero
and dividing by a difference of two of them puts them all in \(F\).
Both operations preserve the graph. Write \(R\) for the number of
points now in \(F\), so \(R>B\sqrt q-1\).

Choose one representative \(v_i\) of each conjugate pair met by
the remaining points, giving \(t\) representatives. Conjugates
have the same neighbors on \(F\). If \(t>0\), let \(I_i(x)\)
indicate \(x-v_i\in H\) for \(x\in F\). By
Lemma~\ref{lem:patterns} for one and two tests, for some constant
\(C_d\) we have
\[
 R t^2(1-1/d)^2
 \le\sum_{x\in F}\left(\sum_{i=1}^t(I_i(x)-1/d)\right)^2
 \le tq+C_dt^2\sqrt q.
\]
Indeed the main terms of each off-diagonal sum cancel and every
diagonal sum is at most \(q\). Taking \(B>4C_d+8\) gives
\(t=O_d(\sqrt q)\). There are at most \(2t\) points off the line,
so \(R\ge\eta q-O_d(\sqrt q)\). Inserting this new lower bound
into the same inequality gives \(t=O_{d,\eta}(1)\).

Thus only boundedly many points are off the line. Now assume that
\(S\) is maximal. Every common neighbor on \(F\) occurs, as all line
points are mutually adjacent. A final use of Lemma~\ref{lem:patterns}
now gives
\begin{equation}\label{eq:level}
                    |S|=q/d^t+O_{d,\eta}(\sqrt q).
\end{equation}
This holds also for \(t=0\), when the entire line occurs. The second
use of the moment inequality bounds the number of
tests \emph{before} we use a counting constant depending on that number.

In the cubic example from the introduction, a density tending to
\(1/6\) would stay bounded away from zero. Passing to a subsequence
makes \(t\) constant in \eqref{eq:level}. The limit would then have to
be \(3^{-t}\), ruling out \(1/6\).

\subsection{Realization and uniformity}

For a point \(x\) outside a line \(L\) of a Desarguesian net,
Brouwer, Goryainov, Shalaginov and Yip\first{15} (Theorem~2.1) show
that \(x\) together with its neighbors on \(L\) lies in a unique
maximal clique.
Here we need to keep an arbitrary fixed number of simultaneous
tests when completing the clique.

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
First take \(d\ge2\) fixed. Given \(t\ge1\), choose \(t\) points on
\(v+F\), \(v\notin F\), with no two conjugate. Each choice rules
out at most two points, so this works for large \(q\), including
even \(q\). The points are mutually adjacent. Adjoin all their
common neighbors on \(F\) and extend to a maximal clique. If a new
conjugate pair occurs outside \(F\), the common neighbors already
included would satisfy \(t+1\) tests. This is impossible since the two counts differ by
\(q(d-1)/d^{t+1}+O_{d,t}(\sqrt q)>0\) for large \(q\). The extension adds at most \(t\) conjugates. Thus
each fixed level is attained up to an error tending to zero
after division by \(q\), with \(F\) itself giving \(t=0\).

Take \(T\) with \(d^{-T}<1/(2K)\) and realize levels \(0,\ldots,T\)
to within \(1/(2K)\). The last witness works for all later levels.
Conversely any density below \(1/K\) is within \(1/K\) of a
sufficiently small positive level. For larger densities apply
\eqref{eq:level} with \(\eta=1/K\). This proves both directions
for every fixed index, recovering the dyadic theorem\refn{3} when
\(d=2\).

Take the largest of the cutoffs for \(2\le d\le4K\), increased
to at least \(K^3\). For \(d>4K\) normalize any maximal clique.
There are always at least two points, since every vertex has a
neighbor. If the size is below \(2m-2\) then it is at most \(q/K\)
by \(dm=q+1\). Otherwise Theorem~\ref{thm:stable} gives size \(q\)
or size at most \(q^{2/3}\le q/K\).

We still need a small maximal clique. Choose \(\omega\in E^\times\)
of order \(m\ge3\), so \(\omega^q=\omega^{-1}\).
For \(v=1/(1+\omega)\) we have \(v^q=1-v\),
\(v^{q-1}=\omega\), and \((1-v)^{q-1}=\omega^{-1}\).
Consequently \(0,1,v\) form a clique with \(v\notin F\).
Every maximal extension is normalized and differs from \(F\),
hence has density at most \(1/K\). This one witness works for
all \(t\ge1\), since also \(d^{-t}<1/K\).
The line gives the remaining level, completing the proof.
\end{proof}

The direction condition has a geometric purpose. With only one
or two allowed directions, a noncollinear triangle is impossible.
Every maximal clique is then a whole line, so the small witness in
the last paragraph cannot exist.

\section{The first two support sizes}\label{sec:gap}

We now specialize to the ordinary Paley graph. Write \(q\) for an
odd prime power and \(\chi\) for the quadratic character on \(E\).
The minimum and examples attaining it were given by Goryainov,
Kabanov, Shalaginov and Valyuzhenich.\first{16} The classification
asked for in Problem~2\refn{4} can be recovered from the geometry
of coherent sets of size \(q+1\) in the Paley two-graph. See
Haemers,\first{17} Case~2, p.~119, and the maximum-clique
theorem of Blokhuis.\refn{10} We include the argument to identify
the signs that will be needed in the gap proof.

\subsection{Signed circles}

Set \(U=\{z\in E:z^{q+1}=1\}\) and
\(\rho(z)=z^{(q+1)/2}\) on \(U\), identifying the field signs
with \(1,-1\) in \(\mathbb C\).
Write \(K_{xy}=\chi(x-y)\), so \(2A=J-I+K\).
Regularity gives \(Kf=\epsilon qf\) on the eigenspace under
consideration.

\begin{prop}\label{prop:modes}
The minimum support size for either sign is \(q+1\). Its
eigenfunctions are precisely the functions
\[
 f(c+uz)=b\,\rho(z)\quad(z\in U),\qquad f=0\text{ elsewhere},
 \qquad \rho(-u^{q-1})=\epsilon ,
\]
where \(c\in E,\ u\in E^\times,\ b\in\mathbb C^\times\).
Each sign also admits a function of support size \(2q-2\).
\end{prop}
\begin{proof}
At a point of maximum modulus, \(Kf=\epsilon qf\) gives
\(q\le|\supp f|-1\). Equality forces constant modulus on
\(S=\supp f\), and equality in the triangle inequality in each
row gives \(f(x)=b\sigma_x\), with signs \(\sigma_x\) satisfying
\(\chi(x-y)=\epsilon\sigma_x\sigma_y\) for distinct \(x,y\in S\).
Fix \(t\in S\). Differences among the \(q\) reciprocals
\(1/(x-t)\), \(x\in S\setminus\{t\}\), all have sign \(\epsilon\),
the product of the three pairwise signs. After translation and
division by one difference, they form a normalized maximum clique.
This is \(F\) by Theorem~\ref{thm:stable} for \(q\ge5\), since an
exceptional field has size below \(q\). At \(q=3\) only two
directions are allowed, so the three points are collinear.

Before normalization the reciprocals thus have the form \(v(F-w)\)
with \(w\notin F\), since zero is missing. For \(a=1/(v(w^q-w))\),
subtracting \(t+a\) from \(S\) gives \(-a\) and
\(-a(x-w^q)/(x-w)\) for \(x\in F\). These give a full coset
of \(U\). For distinct \(z,s\in U\) we have
\[
 (z-s)^{q-1}=-1/(zs),\qquad
 \chi(u(z-s))=\rho(-u^{q-1})\rho(z)\rho(s).
\]
Taking products around a triple gives the required sign, and
comparison with any one row determines the values up to scale.

Conversely these values sum to zero. The displayed identity verifies
the equation on the circle. Off it, at \(c+uB\), the character sum
is a constant times the sum of \(\rho\) on
\[
        z(B-z)^{q-1}=\frac{B^qz-1}{B-z},\qquad z\in U .
\]
These elements lie in \(U\) and are distinct since \(B^{q+1}\ne1\).
The sum is zero. Both signs occur since \(u\mapsto u^{q-1}\)
maps onto \(U\).

Two distinct circles meet in at most two points. Subtracting their
norm equations for unequal centers expresses \(x^q\) as an affine
function of \(x\) with nonzero slope, leaving a quadratic. Equal
centers give disjoint or identical circles. For
\(\zeta\in U\setminus\{1,-1\}\) the circles \(uU\) and
\(u(1+\zeta)+uU\) therefore meet exactly at \(u,u\zeta\).
Take their signed functions with \(b=1\). Subtracting
\(\rho(-\zeta)\) times the second from the first cancels both
common entries, leaving \(2(q+1)-4\) points.
\end{proof}

\subsection{A rank bound on conjugate coordinates}

Write \(X(z)=z,\ Y(z)=z^q\) for \(z\in T\subset E\).
Let \(V_{i,j}\subset E^T\) be the evaluation space of polynomials
of bidegree at most \((i,j)\). A relation is a nonzero vector of
weights annihilating this space under summation.

\begin{lemma}\label{lem:rect}
A relation on \(V_{n,n}\) has at least \(2n+2\) nonzero weights.
If \(n\ge2\) and there are fewer than \(4n\), at least \(2n+2\)
of their locations lie on a single nonzero equation
\(a+bX+cY+dXY=0\).
\end{lemma}
\begin{proof}
For a support of size at most \(2n+1\), isolate any point by
partitioning the others into two groups of size at most \(n\).
A product of \(X\)-differences on one group and \(Y\)-differences
on the other separates the point.

Restrict to a minimally dependent subset of the support and use
the same letters for the restricted spaces. Let \(N\) be its size,
\(W_i=V_{i,i}\), \(H_i=\dim W_i\), and \(h_i=H_i-H_{i-1}\).
We have \(H_n=N-1\). All weights of a minimal relation are nonzero,
so weighting the coordinate pairing by them gives a nondegenerate
form for which \(W_1\) and \(W_{n-1}\) are orthogonal.
If there is no bilinear equation, \(H_1=4\), hence \(h_n\ge3\).
Put
\[
 b_i=\dim V_{i,i-1}-H_{i-1},\qquad a_i=h_i-b_i .
\]
Then \(b_{i+1}\le a_i\), since \(V_{i+1,i}=W_i+XW_i\),
\(X V_{i-1,i}\subset W_i\), and conjugation interchanges the
two rectangular ranks. Also \(b_i>0\) for \(1\le i\le n\).
Otherwise \(W_{i-1}\) is stable under multiplication by \(X\)
and contains every function by interpolation.

If \(i\ge2\) and \(b_i=1\), we claim \(h_i\le2\). Write
\(W=W_{i-1},\, U_1=W+XW,\, U_2=W+YW\).
Both enlarge \(W\) by one dimension. If they coincide,
\(W_i=U_1+YU_1\) adds at most one dimension to \(U_1\).
Otherwise \(U_1\cap U_2=W\). Choose the least \(j<i\) with
\(X^iY^j\notin W\). If \(j>0\), this monomial also lies in
\(YW\), a contradiction. Hence \(U_1=W+E X^i\).
As \(X^iY\in U_1\), we obtain \(W_i\subset U_1+U_2\),
proving the claim.

Starting at \(h_n\ge3\) gives \(b_n\ge2\), then
\(a_{n-1}\ge2\). Continuing backwards gives \(h_i\ge4\)
for \(2\le i<n\). This forces
\(N=H_n+1\ge4+4(n-2)+3+1=4n\). Thus the minimal subset
has a bilinear equation and, by the first assertion, has at least
\(2n+2\) points.
\end{proof}

\subsection{Recovering the complex signs}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Put \(q=p\), \(n=(p-1)/2\), and let a nonzero eigenfunction \(f\)
have support \(S\) of size below \(4n\). Restrict the integer matrix
\(K-\epsilon pI\) to the columns in \(S\). Append as rows the
restrictions of all signed circle functions of opposite sign with
\(b=1\), so all entries are integers.
These annihilate \(f\) by symmetry of \(K\). All full column
minors vanish over \(\mathbb C\), hence also modulo \(p\).
There is a nonzero null vector \(w\) over \(E\), with support
\(T\subseteq S\). The rank argument alone gives only this inclusion.

By Euler's criterion the polynomial
\[
              \sum_{y\in T}w_y(X-y)^n(X^p-y^p)^n
\]
vanishes at every point of \(E\). Its degree is less than \(p^2\).
The exponents \(i+pj\) with \(0\le i,j\le n\) are distinct and
the binomial coefficients in row \(n\) are nonzero modulo \(p\).
Thus \(w\) annihilates \(V_{n,n}\).
Lemma~\ref{lem:rect} puts at least \(p+1\) points on a bilinear
equation. Its \(XY\) coefficient is nonzero by the root bound.
Normalize it to one, conjugate the equation and interchange \(X,Y\).
The difference has degree at most \(p\) in \(X\) after \(Y=X^p\),
so vanishes identically. Completing the norm gives
\((X-c)^{p+1}=R\) with \(R\in\F_p^\times\).
Thus \(T\) contains a full circle.

Its signed function \(h\) with \(b=1\) reduces to a vector in the
kernel of \(K\), since its eigenvalue is \(\pm p\). Subtract a
multiple of this vector from \(w\) to cancel one entry on the circle.
A nonzero remainder would still lie in the kernel of \(K\) and
therefore contain a second circle by the same moment argument.
Two distinct circles use at least \(2p\) points, more than \(|T|\).
Hence \(w\) is proportional to the reduction of \(h\). If \(h\) had the wrong
sign, its appended row would give \(\sum h_y^2=p+1=0\) in \(E\),
which is impossible. Subtract a complex multiple of \(h\) from \(f\)
to cancel a point. A nonzero remainder would yield another circle
inside \(S\) missing that point. Two distinct circles use at least
\(2p\) points, a contradiction. Proposition~\ref{prop:modes}
now gives both extremal values.
\end{proof}

The prime assumption enters when extracting all the rectangular
moments. A longer base-\(p\) expansion can give vanishing binomial
coefficients. The construction at \(2q-2\) alone does not give
a gap for general \(q\).

\section{Joint support and the number of modes}\label{j:section}

For a single eigenfunction the first gap isolates the scalar multiples
of modes. For a subspace, even a short expansion of each basis
vector might use a different list of modes. The key is to find one list
from the union of the supports. We will see why the dimension of the
subspace controls the cancellations on this list.

Throughout this section \(k\) is fixed, \(p\) is a sufficiently large
odd prime, \(E=\F_{p^2}\) and \(P=E\cup\{\infty\}\). Write
\(\chi\) for the quadratic character of \(E\) and \(N,\operatorname{Tr}\)
for norm and trace to \(\F_p\). Recall that a mode of sign \(\epsilon\)
is a \(\{0,1,-1\}\)-valued eigenvector of the conference matrix \(C\)
for \(\epsilon p\), with \(p+1\) nonzero entries.

\subsection{Circles and reduction}

Call the support of a mode of either sign a circle. Those missing infinity
are exactly the norm circles \(N(x-c)=R\), \(R\in\F_p^\times\), by the
minimum-support classification. An affine line \(L=c+v\F_p\) completed
by infinity carries the mode equal to \(1\) on \(L\) and \(\chi(v)\)
at infinity, of sign \(\chi(v)\). Indeed, from a point outside the
line, the directions to its points run once through all directions
except that of \(L\). The sum of the characters over the directions
is zero. The rows on \(L\) and at infinity give the assertion directly.

Translation preserves \(C\), and inversion preserves it up to signs.
For the inversion \(\pi(x)=1/x\) exchanging zero and infinity put
\(\lambda(x)=\chi(x)\) on \(E^\times\), with \(\lambda(0)=
\lambda(\infty)=1\). Then
\[
 C_{\pi(x),\pi(y)}=\lambda(x)\lambda(y)C_{xy}.
\]
Thus \(f'(\pi(x))=\lambda(x)f(x)\) preserves each eigenspace and
transports modes with their signs. In particular, when \(p\ge5\)
a nonzero projective eigenvector of support below \(2p-2\) has a
zero. Move that zero to infinity. The remaining vector has zero
sum by the row at infinity, so Theorem~\ref{thm:gap} and
Proposition~\ref{prop:modes} make it a scalar multiple of a mode.
Conversely the affine example of size \(2p-2\) extends by zero.
This explains the agreement at \(k=2,r=1\).

Two distinct circles meet in at
most two points. Move a common exterior point to infinity and subtract
the two norm equations, obtaining either an inconsistent equation or
a line, which meets a norm circle at most twice. In particular a circle
through infinity is a completed line, by taking two of its finite points.

For a complex eigenvector of sign \(\epsilon\), impose the eigenvector
equations, its zero coordinates, and orthogonality to all modes of sign
\(-\epsilon\). The last equations hold by symmetry of \(C\). This is a
homogeneous integer system. Its rank cannot increase modulo \(p\), so
a nonzero solution gives a nonzero word \(w:P\to E\)
with support contained in the original support and
\begin{equation}\label{j:reduced}
 Cw=0,\qquad \sum_{x\in P}h(x)w(x)=0
 \quad\text{for every mode \(h\) of sign \(-\epsilon\)}.
\end{equation}
The signed coordinate changes preserve both conditions. The first
condition alone will force circles. The second will recover their sign.

\subsection{A contact bound and a covering argument}

We use the following elementary intersection rule. If \(G,D\in E[X,Y]\)
are coprime of bidegrees \((u,v),(i,j)\), their resultant in \(Y\)
is nonzero of degree at most \(uj+vi\) in \(X\), by the Sylvester
determinant. Here \(G\) will be irreducible with \(v>0\). If both
polynomials vanish modulo \(T^a\) along \(X=s+T,\ Y=y(T)\), the
resultant has a zero of order at least \(a\) at \(s\), by its
polynomial B\'ezout identity. We sum these orders at distinct \(s\).

\begin{lemma}\label{j:contact}
Suppose \(G\in E[X,Y]\) is irreducible of bidegree \((b,b)\),
\(b\ge2\), \(2b+1\le p\). If \(n\) distinct marks \((s,s^p)\) lie
on \(G=0\), then
\[
 3n\le 2b(p+1)+12b^2.
\]
\end{lemma}

\begin{proof}
Set \(A=G_X,\ B=G_Y,\ D=Y^p-X,\ H=X^p-Y\), and form
\[
 Q=B^2G_{XX}-2ABG_{XY}+A^2G_{YY},\qquad
 W=2AB(AD+BH)-QDH .
\]
The derivatives \(A,B\) are nonzero and each vanishes at at most
\(2b^2\) marks by the intersection rule. Assume \(n>4b^2\), since
otherwise we are done. At a mark with \(B\ne0\) write
\(X=s+T,\ Y=s^p+y(T)\) on the formal branch, with \(y(0)=0\).
One solves \(G=0\) successively for the coefficients of \(y\), each
with multiplier \(B(s,s^p)\). Differentiation gives \(A=-By'\) and
\(Q=-B^3y''\). Modulo \(T^p\), the differences \(D,H\) are \(-T,-y\).
Writing \(y=TV\) therefore gives
\[
 W\equiv B^3\bigl(2y'(y-Ty')+Ty\,y''\bigr)
   =B^3T^3\bigl(VV''-2(V')^2\bigr)\pmod{T^p}.
\]

If \(G\mid W\), choose a mark with \(AB\ne0\). Then \(V(0)\ne0\)
and \(Z=1/V\) satisfies \(Z''\equiv0\bmod T^{2b-2}\). Since \(2b<p\),
the coefficients in degrees \(2,\ldots,2b-1\) vanish. Consequently
\[
 (Y-s^p)\bigl(Z(0)+Z'(0)(X-s)\bigr)-(X-s)
\]
has contact at least \(2b+1\) with this branch. Its bidegree is at most
\((1,1)\), so the intersection rule gives a contradiction.
Thus \(G\nmid W\). Each degree of \(W\) is at most \(p+1+3b\).
Counting contact of order at least three at the marks with \(B\ne0\)
gives \(3(n-2b^2)\le2b(p+1+3b)\).
\end{proof}

For the rest of this section set \(a=(k+1)(\lfloor\sqrt p\rfloor+1)\).
In particular \(a=O_k(\sqrt p)\) and \(p>100(k+1)a\) for large \(p\).

\begin{lemma}\label{j:rich}
If \(Cw=0\) over \(E\)
and \(|\supp w|\le(k+1)(p+1)\), each point in \(\supp w\) belongs to
a circle containing at least \(p+1-6a\) points of \(\supp w\).
\end{lemma}

\begin{proof}
Suppose \(w\ne0\), move a zero to infinity and put \(T=\supp w\subset E\).
At the marks \((x,x^p)\), \(x\in T\), the weights \(w(x)\)
annihilate every polynomial of bidegree at most \((m,m)\),
\(m=(p-1)/2\), by the rectangular moment equations. Indeed the finite
rows give the zero polynomial
\(\sum_{x\in T} w(x)(X-x)^m(X^p-x^p)^m\),
as its degree is less than \(p^2\) and it vanishes throughout \(E\).
The exponents \(i+pj\), \(0\le i,j\le m\), are distinct and the
binomial coefficients nonzero.
Define the cost of a polynomial as the sum of its two degrees.
Choose a nonzero equation of least cost through the marks.
Its cost is at most \(2a\) since \((a+1)^2>|T|\).
Factor over \(E\). Every factor occurs once and has marks exclusive to
it, since otherwise it could be dropped.

Fix an irreducible factor \(G\) of bidegree \((u,v)\), cost \(d=u+v\).
On its \(n\) exclusive marks, no nonzero equation of smaller cost can
vanish, as it could replace \(G\). Multiplying the weights by the other
factors leaves a relation with all \(n\) coefficients nonzero for the
box of order \(R=m-2a\). Here \(R\ge2d\) for large \(p\).
In particular \(n\ge R+2\) by univariate interpolation. Both
\(u,v\) are positive, since a univariate factor cannot vanish
at \(n>2a\) distinct values of either coordinate.
Every evaluation space on these marks whose two degrees are at most
\(\lfloor R/2\rfloor\) has dimension at most \(n/2\), since it is
orthogonal to itself under the nondegenerate weighted pairing.

Let \(j_0=\lfloor d/2\rfloor\). The box of bidegree
\((j_0,d-1-j_0)\) evaluates injectively, so
\(n\ge2(j_0+1)(d-j_0)>dj_0\). Whenever \(n>dj\), the intersection
rule forces every equation in the \(j\)-by-\(j\) box to be a multiple
of \(G\). For \(j_0\le j<\max(u,v)\) this gives
\(n\ge2(j+1)^2>d(j+1)\). Hence
\(n>d\max(u,v)\ge u^2+v^2\).
The polynomial obtained by conjugating the coefficients of \(G\)
and exchanging \(X,Y\) also vanishes at these \(n\) marks. The intersection
rule forces the two polynomials to be associates. Thus \(u=v=b\).

For \(b\le j\le\lfloor R/2\rfloor\), as long as \(n>2bj\),
the rank of the square box is
\((j+1)^2-(j+1-b)^2\), by counting the multiples of \(G\).
Consequently
\[
 n\ge4b(j+1)-2b^2>2b(j+1).
\]
Induction up to the last index gives
\(n\ge2b(R+1)-2b^2\ge b(p+1-6a)\).
Since \(b\le a\) and \(p>30a\) for large \(p\), Lemma~\ref{j:contact}
excludes \(b\ge2\).

Finally an irreducible bilinear equation through these marks places
them on a circle. Translate one mark to the origin with conjugate
translations, then invert both coordinates and clear denominators.
The constant term before inversion was zero, so the new equation
is affine linear in \(x,x^p\). Its finite solutions form an affine
subspace over \(\F_p\) with at least two points and at most \(p\)
by the polynomial degree bound. Hence it is a line. The chosen mark goes
to infinity. Taking a factor through any specified mark, even at an
intersection, proves the assertion.
\end{proof}

\subsection{Recovering a common list}

\begin{lemma}\label{j:avoid}
Given an affine line \(L\) and \(s\le k\) distinct circles avoiding
infinity,
there is a direction of sign \(-\epsilon\) transverse to \(L\) in
which more than \(6a\) parallel lines miss all \(s\) circles.
\end{lemma}

\begin{proof}
Use the parallel lines \(\operatorname{Tr}(x/u)=t\), \(t\in\F_p\).
Choose \(u\ne0\) so the kernel has sign \(-\epsilon\). This is
possible since the kernel is \(u\) times the trace-zero line.
Vary \(u\) at fixed norm, preserving \(\chi(u)\). There are \(p+1\)
choices and each
direction occurs at most twice, since two choices giving the same
direction differ by a factor in \(\F_p^\times\) of norm one.
The line misses \(N(x-c_i)=R_i\) exactly when
\[
 f_i(t)=\bigl(t-\operatorname{Tr}(c_i/u)\bigr)^2-4R_i/N(u)
\]
is a nonzero square in \(\F_p\). Indeed the two roots of the quadratic
with prescribed trace and norm for \((x-c_i)/u\) must be conjugate.
Distinct roots in \(\F_p\) fail this test.

The \(f_i\) have simple roots. A common root would force
\(\operatorname{Tr}((c_i-c_j)/u)\) to have one of at most four
values, determined by the fixed norms and radii. For distinct centers,
each value allows at most two choices of \(u\), since trace and norm
determine an element up to conjugation. Equal centers have different
radii and permit no common root. Avoid these exclusions and the
direction of \(L\). Lemma~\ref{lem:patterns} then gives
\(p/2^s+O_k(\sqrt p)>6a\) such lines, with the case \(s=0\) immediate.
\end{proof}

\begin{lemma}\label{j:lift}
For a set \(S\subset P\) with \(|S|\le k(p+1)\), one list of at most
\(k\) modes of sign \(\epsilon\) on distinct circles suffices to
express every eigenvector of that sign supported in \(S\).
The individual modes may be nonzero outside \(S\).
\end{lemma}

\begin{proof}
Let \(\mathcal L\) consist of the circles missing at most \(6a+2k\)
of their points from \(S\). There are at most \(k\) of them, since
\(k+1\) would account for at least
\[
 (k+1)(p+1-6a-2k)-2\binom{k+1}{2}>k(p+1)
\]
points of \(S\). Put \(S'=S\cup\bigcup\mathcal L\), so that
\(|S'|\le k(p+1)+k(6a+2k)\le(k+1)(p+1)\).
If a word in the kernel of \(C\) over \(E\) is supported in \(S'\),
each nonzero position is on a circle carrying at least \(p+1-6a\)
nonzero positions by Lemma~\ref{j:rich}. Every such circle is in
\(\mathcal L\), since any other circle meets \(\bigcup\mathcal L\)
in at most \(2k\) points.

We claim that a nonzero word \(w\) on \(S'\) satisfying
\eqref{j:reduced} forces some circle in \(\mathcal L\) to carry
a mode of sign \(\epsilon\), with \(w\) nonzero at every point
private to that circle, meaning a point on no other listed circle.
Indeed, choose a circle carrying at least \(p+1-6a\) nonzero
positions. Move a private nonzero position to infinity. The circle
is now \(L\cup\{\infty\}\) and the other circles are finite.
On each line \(M\) of sign \(-\epsilon\), orthogonality to its
completed line mode gives
\(\sum_{x\in M}w(x)=\epsilon w(\infty)\).
The parallels of Lemma~\ref{j:avoid} thus give more than \(6a\)
distinct points of \(L\) with value \(\epsilon w(\infty)\).

Subtract \(\epsilon w(\infty)\) times the completed line mode on
\(L\), whatever its sign. The remainder still lies in the kernel
modulo \(p\) and is supported on the listed circles. No private point
of \(L\cup\{\infty\}\) can survive. Otherwise Lemma~\ref{j:rich}
would put it on a circle carrying at least \(p+1-6a\) nonzero
positions. Such a circle must be listed by the intersection bound,
and the only candidate has too many zeros. Comparing at infinity now
forces the sign of \(L\) to be \(\epsilon\), since \(p\) is odd.
All its private points had nonzero values. Undoing the change of
coordinates proves the claim.

For each listed circle admitting sign \(\epsilon\), choose such a mode
and a private point in \(S\). Given a complex eigenvector supported
in \(S\), subtract multiples of these modes to kill all chosen
coordinates simultaneously. A nonzero remainder would yield by
\eqref{j:reduced} a nonzero word on \(S'\) still vanishing at these
coordinates, contradicting the claim. The list depends only on
\(S\) and the sign.
\end{proof}

\subsection{Counting cancellations}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Write a basis of the subspace as the coordinates of
\(F:P\to\mathbb C^r\). Its values span \(\mathbb C^r\).
For the lower bound we may suppose \(|\supp F|\le k(p+1)\).
By Lemma~\ref{j:lift} and the restriction on the number of modes,
\[
 F=\sum_{i=1}^k h_i a_i
\]
on distinct circles with \(a_i\ne0\). At \(x\) let \(n_x\) count the
circles through \(x\), let \(s_x=\mathbf1_{\{F(x)\ne0\}}\), and let
\(D_x\) count ordered pairs of distinct indices meeting there with
\(a_i=\pm a_j\). Then
\[
 2(n_x-s_x)\le n_x(n_x-1)+D_x .
\]
For \(n_x\ge3\) the first term suffices. A lone term cannot cancel,
and a cancelling pair contributes twice to \(D_x\).

Choose \(r\) of the \(a_i\) forming a basis. Each remaining vector
agrees up to sign with at most one basis vector. Thus at most
\((k-r)(k-r-1)+2(k-r)\) ordered pairs agree up to sign.
Each pair meets at most twice, so summing gives
\[
 |\supp F|\ge k(p+1)-k(k-1)-(k-r)(k-r+1).
\]

For equality choose distinct \(b_1,\ldots,b_k\in\F_p\). By
Lemma~\ref{lem:patterns} applied to \(X\) and the polynomials
\(X+(b_i-b_j)^2\) for \(i\ne j\), taking each just once, there is a
nonzero square \(w\in\F_p\) for which all \(w+(b_i-b_j)^2\), \(i\ne j\),
are nonsquares.
Choose \(v,u\in E^\times\) with \(\chi(v)=-\epsilon\) and \(N(u)=-w\).
On the circles
\[
 2vb_i+vuU,\qquad U=\{z:N(z)=1\},
\]
use the modes \(h_i(2vb_i+vuz)=\rho(z)=z^{(p+1)/2}\).
Their sign is \((-1)^{(p+1)/2}\chi(vu)=\epsilon\), since
\(\chi(u)=(-1)^{(p-1)/2}\).
Circles \(i,j\) meet at the two points \(v(b_i+b_j\pm t)\), where
\(t^2=w+(b_i-b_j)^2\) and \(t^p=-t\).
At either point their norm-one coordinates \(z,z'\) satisfy
\(vu(z-z')=2v(b_j-b_i)\). The chord identity gives
\(\epsilon\rho(z)\rho(z')=\chi(2v(b_j-b_i))=-\epsilon\).
Thus the two modes have opposite values at both crossings. In
particular there are no triple crossings.

Assign the first basis vector to \(k-r+1\) circles and a different
remaining basis vector to each of the others. Private points witness
rank \(r\). Every pair saves two positions relative to counting with
multiplicity, and each pair in the first group saves two more.
This attains the bound with \(F(\infty)=0\). Its support exceeds
\((k-1)(p+1)\) for large \(p\), so fewer than \(k\) modes cannot
generate it.

When \(k=r\) the restriction on generators follows from dimension.
The affine adjacency matrix satisfies \(2A=J-I+C|_{E\times E}\).
The row at infinity gives zero sum for a conference eigenvector
vanishing there. Conversely, an affine eigenvector with eigenvalue
\((\epsilon p-1)/2\) has zero sum since this eigenvalue differs from
the valency. Extension by zero therefore identifies the two spaces,
and the affine minimum is \(r(p+2-r)\).
\end{proof}

The difference between the two support questions is already visible
with two circles. In the construction for \(k=2\), their modes have
opposite values at the two crossings. Their sum vanishes at both
crossings and uses \(2p-2\) points. Keeping both modes as independent
coordinates retains the crossings and uses \(2p\) points. The last
term of \eqref{eq:joint} measures exactly how much cancellation a
drop in dimension allows.

\clearpage
\section{Formal proofs}\label{sec:formal}
The \href{https://github.com/CARL-JOSEPH-LEE/paley-cliques-and-supports/tree/8fba35f1934efc50ea5c46d4cb6153fec230e807}{Lean 4.36.0 project} includes the original
Goldbach sources and three applications. The links below point to
the original declarations or to the applications at fixed revisions.
The pair (index, direction count) is \((d,m)\) here, \((a,d)\) in
\texttt{PowerCliqueSpectrum} and \((m,d)\) in
\texttt{GeneralizedPaleyStability}. The fixed-index proof includes
\(d=2\). The final combination uses the earlier dyadic theorem there.
In Section~\ref{sec:incidence} the formal width \(W\) denotes \(J\),
with \(LW\le\lfloor\sqrt q\rfloor\) eventually for every fixed \(L\),
and the chart may be taken over the algebraic closure. For the sign
counts in Lemma~\ref{lem:patterns}, Lean uses the upper estimate
and a threshold form of the lower estimate.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.09}
\begin{tabular*}{\linewidth}{@{}p{.39\linewidth}@{\extracolsep{\fill}}p{.57\linewidth}@{}}
\toprule
Result & Lean proofs\\
\midrule
\ref{thm:uniform}\enspace Uniform approximation & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum.lean\#L373-L410}{uniformity}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum.lean\#L298-L339}{large index}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum.lean\#L169-L185}{fixed index}\\
\ref{cor:my}\enspace Martin--Yip converse & \href{https://github.com/CARL-JOSEPH-LEE/paley-cliques-and-supports/blob/8fba35f1934efc50ea5c46d4cb6153fec230e807/QuadraticLimits.lean\#L60-L100}{limit set}, \href{https://github.com/CARL-JOSEPH-LEE/paley-cliques-and-supports/blob/8fba35f1934efc50ea5c46d4cb6153fec230e807/QuadraticLimits.lean\#L34-L55}{cofinal orders}\\
\ref{thm:gap}\enspace Support gap & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L2001-L2047}{gap}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L1327-L1376}{attainment}, \href{https://github.com/CARL-JOSEPH-LEE/paley-cliques-and-supports/blob/8fba35f1934efc50ea5c46d4cb6153fec230e807/SecondSupport.lean\#L11-L65}{two sizes}\\
\ref{thm:joint}\enspace Joint minimum & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights.lean\#L487-L548}{hierarchy}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights.lean\#L96-L139}{lower bound}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights.lean\#L469-L484}{construction}\\
\ref{cor:affine}\enspace Affine weights & \href{https://github.com/CARL-JOSEPH-LEE/paley-cliques-and-supports/blob/8fba35f1934efc50ea5c46d4cb6153fec230e807/AffineWeights.lean\#L41-L81}{diagonal}, \href{https://github.com/CARL-JOSEPH-LEE/paley-cliques-and-supports/blob/8fba35f1934efc50ea5c46d4cb6153fec230e807/AffineWeights.lean\#L9-L38}{restriction}\\
\ref{thm:stable}\enspace Exceptional fields & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L1202-L1279}{classification}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L1052-L1091}{uniqueness}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L925-L977}{field}\\
\ref{lem:pure}\enspace Pure powers & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L597-L651}{paired powers}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L272-L362}{interpolation}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L365-L388}{splitting}\\
\ref{lem:tests}\enspace Power conditions & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Torus.lean\#L544-L587}{grid}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Torus.lean\#L721-L789}{auxiliary polynomial}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Torus.lean\#L848-L888}{bound}\\
\ref{lem:patterns}\enspace Prescribed patterns & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Torus.lean\#L1108-L1171}{neighbors}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Patterns.lean\#L61-L136}{quadratic signs}\\
\ref{prop:rich}\enspace Dense incidence & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum.lean\#L56-L103}{incidence}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum.lean\#L121-L159}{line chart}\\
\ref{lem:irank}\enspace Rank estimate & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Interpolation.lean\#L25-L123}{span}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Interpolation.lean\#L138-L170}{marks}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L356-L426}{Hermite data}\\
\ref{lem:icurve}\enspace Interpolation & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Interpolation.lean\#L184-L282}{curve}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Interpolation.lean\#L613-L777}{binary digits}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Interpolation.lean\#L1214-L1280}{width}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L766-L922}{pole}\\
\ref{lem:irigid}\enspace Rigidity & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Rigidity.lean\#L339-L393}{relation}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Rigidity.lean\#L638-L677}{classification}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Rigidity.lean\#L690-L807}{budget}\\
\S\ref{sec:conclude}\enspace Clique densities & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Geometry.lean\#L132-L247}{inversion}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Torus.lean\#L1257-L1316}{moment}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum/Geometry.lean\#L449-L530}{realization}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/1c68f73f58e3b01f9bc1f00074676a7c204e560d/lean/Conjectures/ArxivProblems/PowerCliqueSpectrum.lean\#L219-L266}{triangle}\\
\ref{prop:modes}\enspace Minimum supports & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L1134-L1155}{adjacency}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L1245-L1273}{modes}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L1620-L1663}{ovals}\\
\ref{lem:rect}\enspace Sparse relations & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L386-L453}{rectangle}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L567-L592}{sparsity}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L1898-L1993}{lifting}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/81da0d00df19b25258a491ef28a082b3b08c6a15/lean/Conjectures/ArxivProblems/PaleySupportGap.lean\#L1001-L1010}{circle}\\
\S\ref{j:section}\enspace Projective model & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Projective.lean\#L98-L134}{reduction}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Projective.lean\#L213-L324}{charts}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Projective.lean\#L600-L660}{circles}\\
\ref{j:contact}\enspace Contact bound & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Components.lean\#L455-L500}{contact}\\
\ref{j:rich}\enspace Finding circles & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Components.lean\#L764-L808}{balance}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Components.lean\#L837-L899}{components}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Lifting.lean\#L116-L164}{rich circle}\\
\ref{j:avoid}\enspace Avoidance & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Patterns.lean\#L334-L366}{projection}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Patterns.lean\#L435-L477}{ovals}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Patterns.lean\#L534-L591}{avoidance}\\
\ref{j:lift}\enspace Lifting & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Lifting.lean\#L393-L516}{forcing}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Lifting.lean\#L530-L588}{remainder}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Lifting.lean\#L607-L682}{lifting}\\
\S\ref{j:section}\enspace Sharpness & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Counting.lean\#L138-L196}{twins}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights/Counting.lean\#L300-L365}{cancellation}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights.lean\#L255-L346}{arrangement}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/cc2d0241c2d7eacb94f79bf6528605d9edfe621f/lean/Conjectures/ArxivProblems/PaleyJointWeights.lean\#L390-L402}{upper bound}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent Run \texttt{lake build} followed by
\texttt{lake env lean Audit.lean}. The audit checks the transitive
axiom dependencies of all project theorems. Only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound} occur.

\Hd{Acknowledgments.} I thank the members of \href{https://www.goldbach.tech/}{Our Goldbach Community} for making proof verification public.
I thank Martin and Yip for the converse question and Goryainov, Masley and Shalaginov for Problem~2.

\Hd{Use of AI.} AI systems were the primary tools for mathematical
exploration, proof development, Lean formalization, literature searches,
drafting and revision. The author takes responsibility for the paper.
Lean verifies the formal statements only.

\clearpage
\section*{References}
\addcontentsline{toc}{section}{References}
\begingroup\small
\newcommand{\bibentry}[2]{\par\smallskip\noindent\hangindent=2.2em\makebox[2.2em][l]{\hypertarget{ref#1}{[#1]}}#2\par}
\bibentry{1}{G. Martin and C. H. Yip, \href{https://doi.org/10.1090/proc/17035}{Distribution of power residues over shifted subfields and maximal cliques in generalized Paley graphs}, Proc. Amer. Math. Soc. \textbf{153} (2025), 109--124. See \href{https://personal.math.ubc.ca/~gerg/papers/downloads/DPRSSMCGPG.pdf\#page=15}{p.~123, final paragraph of Section 6}.}
\bibentry{2}{Z. Li, \href{https://hexagonmath.org/2612.12340v1}{The clique gap in Paley graphs of square order}, Hexagon 2612.12340v1 (2026).}
\bibentry{3}{Z. Li, \href{https://hexagonmath.org/2612.12551v1}{Dyadic limits for maximal cliques in Paley graphs}, Hexagon 2612.12551v1 (2026).}
\bibentry{4}{S. Goryainov, A. Masley and L. Shalaginov, \href{https://doi.org/10.1016/j.disc.2022.112853}{On a correspondence between maximal cliques in Paley graphs of square order}, Discrete Math. \textbf{345} (2022), 112853. See \href{https://arxiv.org/pdf/2102.03822v3\#page=2}{Problem 2}.}
\bibentry{5}{V. K. Wei, \href{https://doi.org/10.1109/18.133259}{Generalized Hamming weights for linear codes}, IEEE Trans. Inform. Theory \textbf{37} (1991), 1412--1418.}
\bibentry{6}{B. De Bruyn, S. Goryainov, Y. Xie, W. Yan and F. Zullo, \href{https://arxiv.org/abs/2611.25727v2}{Fourier bases from optimal eigenfunctions of Paley graphs of square order}, arXiv:2611.25727v2 (2026).}
\bibentry{7}{A. Couvreur, \href{https://doi.org/10.5802/jtnb.752}{Differential approach for the study of duals of algebraic-geometric codes on surfaces}, J. Th\'eor. Nombres Bordeaux \textbf{23} (2011), 95--120.}
\bibentry{8}{T. Sz\H onyi, \href{https://doi.org/10.1016/S0012-365X(99)00097-7}{Around R\'edei's theorem}, Discrete Math. \textbf{208--209} (1999), 557--575.}
\bibentry{9}{Sz. L. Fancsali, P. Sziklai and M. Tak\'ats, \href{https://arxiv.org/pdf/1407.5638\#page=4}{The number of directions determined by less than \(q\) points}, J. Algebraic Combin. \textbf{37} (2013), 27--37.}
\bibentry{10}{A. Blokhuis, \href{https://doi.org/10.1016/1385-7258(84)90036-2}{On subsets of \(\mathrm{GF}(q^2)\) with square differences}, Indag. Math. (Proc.) \textbf{87} (1984), 369--372.}
\bibentry{11}{P. Sziklai, \href{https://doi.org/10.1016/S0012-365X(99)00096-5}{On subsets of \(\mathrm{GF}(q^2)\) with \(d\)th power differences}, Discrete Math. \textbf{208--209} (1999), 547--555.}
\bibentry{12}{S. Goryainov, L. Shalaginov and C. H. Yip, \href{https://doi.org/10.1016/j.ffa.2022.102150}{On eigenfunctions and maximal cliques of generalised Paley graphs of square order}, Finite Fields Appl. \textbf{87} (2023), 102150.}
\bibentry{13}{S. A. Stepanov, \href{https://doi.org/10.1070/IM1969v003n05ABEH000834}{On the number of points of a hyperelliptic curve over a finite prime field}, Math. USSR-Izv. \textbf{3} (1969), 1103--1114.}
\bibentry{14}{A. Cochrane, \href{https://arxiv.org/abs/2612.36673}{Breaking the square-root barrier for Paley cliques and bilinear character sums}, arXiv:2612.36673 (2026).}
\bibentry{15}{A. E. Brouwer, S. Goryainov, L. Shalaginov and C. H. Yip, \href{https://doi.org/10.1007/s10623-026-01850-w}{Cliques in Paley graphs of square order and in Peisert graphs}, Des. Codes Cryptogr. \textbf{94} (2026), article 101.}
\bibentry{16}{S. Goryainov, V. V. Kabanov, L. Shalaginov and A. Valyuzhenich, \href{https://doi.org/10.1016/j.ffa.2018.05.001}{On eigenfunctions and maximal cliques of Paley graphs of square order}, Finite Fields Appl. \textbf{52} (2018), 361--369.}
\bibentry{17}{W. H. Haemers, \href{https://doi.org/10.1016/S0195-6698(13)80078-9}{Regular 2-graphs and extensions of partial geometries}, European J. Combin. \textbf{12} (1991), 115--123. See \href{https://pure.uvt.nl/ws/files/996845/REGULAR_.PDF\#page=5}{p.~119, Case~2}.}
\endgroup
\end{document}